\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,titlesec,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{182F43}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{A14B25}
\usepackage{booktabs}
\usepackage[font=small,labelfont={bf,color=ink},labelsep=period]{caption}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={Critical Casimir forces in three-dimensional Ising films},pdfauthor={K. Hübner},pdfsubject={Critical Casimir forces and their asymmetry at every film thickness},pdfkeywords={Ising model, critical Casimir effect, film forces, surface fields, finite-size scaling}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection}{.65em}{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexcite}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\per}{\mathrm{per}}
\newcommand{\Fac}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf1}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\src}[2]{\href{https://github.com/TheoryLandscape/three-dimensional-ising-model-lean/blob/556d5061f6ba8ddf87e684cc077620ae24f5ca06/#1.lean}{\texttt{#2}}}
\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}
\noindent{\LARGE\color{ink}\bfseries Critical Casimir forces in\\[3pt]three-dimensional Ising films\par}
\vspace{10pt}
\noindent{\large\bfseries K. H\"ubner}\quad
{\small\href{mailto:k.a.huebner@web.de}{k.a.huebner@web.de}
\quad\textbar\quad
\href{https://orcid.org/0009-0001-6425-9527}{ORCID 0009-0001-6425-9527}}\par
\vspace{10pt}
\begin{abstract}
We derive two-sided $d^{-3}$ bounds for the critical Casimir force per unit area in the simple cubic Ising model without assuming finite-size scaling, hyperscaling or any critical exponent. At zero bulk field the bounds hold for films of thickness $d$ with like or opposite fixed walls and for periodic boundaries. Opposite walls repel more strongly than like walls attract at every separation. We prove that even the difference of these magnitudes has order $d^{-3}$, so the two signed forces cannot cancel at leading order. Using additional results on the bulk spin field, we show that multiplying each of the three force magnitudes and the excess repulsion by $d^3$ gives a positive finite limit. A further comparison of four-spin correlations shows that the limiting ratio of repulsion to attraction is strictly greater than $4/3$.
\end{abstract}

\section{Critical forces and their amplitudes}
\paragraph{What is new.}
Finite-size scaling has long predicted the inverse-cube law \cite{DD,FG}. We derive it directly from the lattice model, without assuming a power law for bulk correlations or taking a continuum limit. When the film grows by one layer, the cost of reversing a wall \cite{K} drops by the \emph{sum} of the two force magnitudes. Here we bound each force separately and prove that their \emph{difference} also has order $d^{-3}$.

\paragraph{Model and sign convention.}
On the simple cubic lattice we give a spin configuration weight $\exp(K\sum_{\{i,j\}}\sigma_i\sigma_j)$, with each nearest-neighbour bond counted once and no bulk field. Two fixed layers of transverse area $W^2$ lie $d$ bonds apart and carry like $(++)$ or opposite $(+-)$ spins. We also consider periodic boundaries $(\per)$ with normal period $d\ge3$. Writing $p_\infty$ for the bulk log partition function per site, we set
\[
 q_b(d)=\lim_{W\to\infty}W^{-2}\log Z_b(W,d),\qquad
 \Fac_b(d+\tfrac12)=q_b(d+1)-q_b(d)-p_\infty .
\]
At fixed $d$ the transverse seams cost $O(Wd)$ in the log partition function, so free and periodic sides give the same limit. We measure the force in units of $k_{\rm B}T$ per transverse lattice area, taking repulsion as positive. We compare the magnitudes
\[
 \mathcal A_d=-\Fac_{++}(d+\tfrac12),\qquad
 \mathcal R_d=\Fac_{+-}(d+\tfrac12),\qquad
 \mathcal P_d=-\Fac_{\per}(d+\tfrac12).
\]

\begin{thm}[Critical film forces]\label{main}
At $K=K_c$, the two spatial estimates of Section~\ref{inputs} imply
\[
 \mathcal A_d\asymp\mathcal R_d\asymp\mathcal P_d
 \asymp(\mathcal R_d-\mathcal A_d)\asymp d^{-3}
 \qquad(d\to\infty).
\]
Here each quantity lies between positive constant multiples of $d^{-3}$ for large $d$. Moreover, there is a $\delta>0$ such that $\mathcal R_d\ge(1+\delta)\mathcal A_d>0$ for every $d\ge1$.

Under the observation hypotheses of Section~\ref{noise} there exist finite positive $a_+,a_-,a_p$ such that
\[
 d^3(\mathcal A_d,\mathcal R_d,\mathcal P_d,\mathcal R_d-\mathcal A_d)
 \longrightarrow 2(a_+,a_-,a_p,a_--a_+),
 \qquad a_-/a_+\ge 4/3 .
\]
If the bulk hypotheses of Section~\ref{alternative} and Appendix~\ref{strictfour} also hold, then $a_-/a_+>4/3$.
\end{thm}

\subsection{What wall reversal measures}
Let $f_d=q_{++}(d)-q_{+-}(d)$ be the cost per unit area of reversing a wall. Theorem~2 of \cite{K} gives $f_d\asymp d^{-2}$ with a perimeter error at finite width. Taking the thickness difference of this cost and averaging the two signed forces give distinct combinations of the magnitudes
\[
 f_d-f_{d+1}=\mathcal R_d+\mathcal A_d,\qquad
 \tfrac12(\Fac_{+-}+\Fac_{++})(d+\tfrac12)
       =\tfrac12(\mathcal R_d-\mathcal A_d).
\]
Knowing the first combination leaves open whether the second has a leading term. Cancellation occurs in a familiar approximation away from criticality. Above the critical temperature and at separations much larger than the bulk correlation length, the leading odd transfer mode gives equal and opposite forces \cite[(69)--(70)]{Has12}.

To isolate the difference, we ask how much it costs to fix the middle layer of a film whose ends carry opposite spins. The probability of this event is a ratio of three partition functions. Integrating a spin inequality of van Beijeren \cite[\S4, (6a), (7b)]{vB} gives a comparison of these probabilities at consecutive thicknesses. Taking logarithms yields
\[
 \mathcal R_d-\mathcal A_d\ \ge\ \mathcal R_{2d}+\mathcal R_{2d+1}
 \qquad(d\ge1,\ 0\le K<\infty).
\]
Multiplying by $d^3$ and taking the limit gives $2(a_--a_+)\ge a_-/2$, hence $a_-/a_+\ge4/3$. Equality would require the extra cost per unit area of fixing the middle layer between opposite walls to be $o(d^{-2})$. Using the bulk four-point estimates, Appendix~\ref{strictfour} bounds this cost below by $c_*d^{-2}$ for all large $d$. Thus $3a_-/4-a_+\ge c_*>0$, which rules out equality. It follows that $\mathcal R_d/\mathcal A_d>4/3$ for all sufficiently large $d$, with no explicit threshold.

\subsection{From bounds to limits}
The power three comes from the geometry of the film and a discrete derivative. Across an area $W^2$ we can fit roughly $(W/d)^2$ pairs of correlated blocks at separation comparable to $d$. Buffers between pairs preserve a fixed positive contribution from each pair, even after conditioning on the others. A matching upper bound comes from revealing patches of diameter comparable to $d$. Together with the midpoint comparison, these estimates give residual free energies of order $d^{-2}$ per unit area. Convexity then bounds a one-layer difference by slopes over intervals of length comparable to $d$, supplying the additional factor $d^{-1}$. Sections~\ref{inputs} and~\ref{strict} carry out this argument using only the two spatial estimates and lattice inequalities. No continuum limit enters these order bounds.

Two-sided bounds still allow oscillations of the scaled forces. To rule them out, Section~\ref{noise} compares films at any two sufficiently large integer separations. Fixing an entire plate is an increasingly rare event, so weak convergence of the bulk spin field gives little direct information about its probability. We instead predict the event from noisy observations around the plate. On a second lattice the same predictions can be bounded by fixing spins on slightly larger sets. The change in geometry can be chosen to realize every target separation, and its cost can be controlled uniformly in the transverse area.

The spatial estimates come from \cite{K}. For the observation step we give two routes, using either Huang \cite{H} or the results and formal sources of Chang, Liu, Ma and Xu \cite{I,II,Source}. These are recent preprints. Section~\ref{alternative} develops the second route, which also supplies the bulk inputs for the strict inequality in Appendix~\ref{strictfour}. Section~\ref{wall} extends the force limits to a class of nonuniform surface fields and bonds in the same bulk model. Section~\ref{companion} compares the results with simulations and describes the scope of the Lean companion \cite{Comp}.

\subsection{Relation to earlier work}
\paragraph{Reflection and pinning.}
Van Beijeren \cite[\S4]{vB} used the inequalities of Lebowitz \cite{Leb} to prove that the magnetization of the middle layer varies monotonically with thickness. See also Aizenman \cite[Appendix F]{MA}. Section~\ref{folding} applies that argument to the probability of fixing the \emph{whole} layer. The summed comparison needed for $a_-/a_+\ge4/3$ also follows from Ding, Song and Sun \cite[Theorem~1.1]{DSS}. We use a mixed-field inequality of Klein and Yang \cite{KY} to establish convexity of the residual difference. None of these sign arguments by itself estimates how much of the difference survives in the limit.

\paragraph{Changing scale.}
Goel \cite[Proposition~4.5 and Appendix D]{Surface} bounds the cost of reversing a wall near criticality by fixing successive patches. His analysis of the massive limit also uses a diagonal transfer sum and doubling of the transverse periods \cite[\S\S4.3--4.4]{Mass}. We use the cut estimate of \cite{K} for three separate statistics at criticality and take their area limits before passing to the forces.

The closest precedent for comparing lattice spacings is Huang's proof of strong convergence of the centred joint density of a cube and a separated exterior \cite[Theorem~16.5]{H}. Several ingredients already appear there. Lemma~14.5 treats the cost of extreme assignments by splitting a set into patches, and Theorem~14.9 approximates hard pins on a cube or its boundary by finite fields. The argument for Lemma~15.7 covers rare assignments, while the proof preceding (16.17) uses two noisy predictions to obtain a uniform approximation. A related estimate for information between separated regions uses patches on a separator \cite[Theorem~19.1]{H}.

For the film we need to turn this uniform approximation into an inequality between \emph{different} lattices. We compare the predictions for constant wall assignments with the largest and smallest spin configurations on the receiving lattice. The periodic case uses the same geometry with a second moment. In both cases the control of the wall positions and the perimeter error is what allows us to take a limit per unit area.

\paragraph{Continuum and lattice comparisons.}
Reflection positivity implies attraction for mirror objects \cite{Bachas}. For conformal defects with energy density $-E_{ij}/d^2$, the inequalities in \cite[Appendix E]{DKPW} and \cite[Theorem~3.2]{KRS} give $E_{+-}\le E_{++}=E_{--}$ for spin-reversed walls. In our signs this reads $-a_-\le a_+$, leaving the ratio of the two positive magnitudes open. The holographic proposal of \cite{Miao} compares a Casimir coefficient with a displacement-operator normalization.

The lattice difference used here is standard in simulations \cite{VG}. For aspect ratios see \cite{Hucht}, and for surface fields and disorder see \cite{VMD,Dis}. Matos \cite[(1.2)]{Matos} studies the slab limit of the difference between twisted and periodic free energies. A twist changes the bonds across a seam, whereas our comparison reverses a fixed wall. Exact strip calculations and rigorous finite-size corrections are available in two dimensions \cite{AM,GM}. The magnitude ratio is $23$ in the two-dimensional strip \cite[(71)]{NN} and $4$ in the competing-wall mean-field theory \cite[(15)]{DVD}. Neither value determines the ratio on the simple cubic lattice.

\section{Spatial inputs and finite-width reduction}\label{inputs}
We work at $K=K_c$ and measure distances in the maximum norm. Two spatial estimates will play different roles. The first bounds the cost of changing boundary conditions, even after some spins have been fixed. The second ensures that two blocks a distance comparable to their size apart still have appreciable correlation.
\paragraph{Separated assignments.}
Suppose $I,J$ are at distance at least $r$ and $\operatorname{diam} I\le Cr$. In any finite subgraph of the cubic lattice, with arbitrary earlier pins outside $I\cup J$, the joint probability of any assignments on $I,J$ divided by the product of their marginal probabilities lies in $[B^{-1},B]$ for a constant $B=B(C)$ \cite[Lemma~3]{K}.

A useful consequence is local comparison. Suppose two systems have the same interactions and pins out to distance $r$ from a patch of diameter at most $Cr$. Condition on a common separating shell. The probability of the patch assignment given the shell spins is comparable to its value in a free box with the earlier interior pins retained. Averaging over either exterior law preserves this comparison. The same argument applies in a local lift of a periodic box and in the bulk or cylinder limit. We use free transverse sides unless otherwise specified.

\paragraph{Correlated blocks.}
In the free cube of radius $R$ centred at the origin take the blocks $\{0,\ldots,m-1\}^3$ and its translate by $3me_1$, with $m=\lfloor\delta R\rfloor$. For a fixed sufficiently small $\delta>0$ both blocks lie in the central half of the cube. For all large $R$ the correlation coefficient of their spin sums is bounded below by a constant $c>0$ \cite[Lemma~4]{K}.

These two inputs follow from Huang \cite[Corollary~14.10]{H} and Goel \cite[Lemma~4.2]{G}, respectively. The alternative argument in \cite[Appendix A]{K} obtains both from estimates in \cite{I,Source}, independently of the observation argument below.

\subsection{Three statistics of a pair of layers}
To remove the surface terms before comparing film thicknesses, we view both walls as events in a stationary cylinder. With fixed walls we measure the change in probability of one assignment when the other is imposed. For periodic boundaries we instead sum over all assignments.
Let $X_j$ be the layer chain in a stationary cylinder. For the transverse bond sum $H$, its symmetric transfer matrix, Perron data, stationary law and kernel are
\[
 T_{uv}=e^{K[H(u)/2+u\cdot v+H(v)/2]},\qquad
 T\psi=\lambda\psi,\quad\|\psi\|_2=1,\quad
 \pi_u=\psi_u^2,\quad P_{uv}=T_{uv}\psi_v/(\lambda\psi_u).
\]
The single-site transfer matrix has eigenvalues $2\cosh K,2\sinh K>0$. Taking tensor products and then a diagonal congruence proves positive definiteness of $T$, and the symmetry of $T$ makes $P$ reversible. For disjoint spin sets $A,B$ let $p_i,q_j$ be the probabilities of assignments $i,j$ and put $r_{ij}=\Prob(A=i,B=j)/(p_iq_j)$. The three statistics we need are
\begin{align*}
 G_+(A,B)&=\log r_{+,+},&
 G_-(A,B)&=-\log r_{+,-},&
 \D(A,B)&=\log\sum_{ij}p_iq_jr_{ij}^2 .
\end{align*}
A sign denotes a constant assignment. Spin FKG makes the two signed logarithms nonnegative, and $\D$ is the order-two R\'enyi divergence from independence. For full layers at distance $n$ denote these statistics by $H_W^b(n)$, with $b=+,-,p$, respectively. Spin reversal gives $\psi_+=\psi_-$, so reversibility yields
\begin{equation}\label{layer}
 r_{+,s}=\frac{(T^n)_{+,s}}{\lambda^n\psi_+^2},
 \qquad
 \exp H_W^p(n)=\sum_{u,v}\pi_u(P^n_{uv})^2/\pi_v=\tr P^{2n}.
\end{equation}
The trace closes a path of length $2n$. This factor of two will enter the conversion between the periodic residual and its amplitude.

\begin{lem}[Area comparison]\label{cut}
For each statistic and fixed $n\ge1$ there is $h_b(n)$ such that for $W\ge8n$
\[
 |H_W^b(n)-W^2h_b(n)|\le C W/n.
\]
The same estimate holds for two square patches of side $W$ at separation $n$ in the infinite bulk. Also $0\le h_b(n)\le C/n^2$.
\end{lem}
\begin{proof}
First reveal one layer in patches of diameter $O(n)$, comparing its probabilities with and without the other layer assigned. Each of the $O((W/n)^2)$ steps changes the log ratio by a bounded amount. Thus $|\log r|\le C(W/n)^2$, which bounds all three statistics by the same order.

To control the effect of lateral boundaries, divide the transverse square of a $kW$ cylinder into $k^2$ tiles of side $W$. Before cutting the bonds, omit a rim of width $n$ from both observed layers in every tile. Restoring a patch $E$ on the first layer costs $O(1)$ in either signed log ratio by comparison with and without the second layer assigned, keeping the earlier first-layer pins. In the sum defining $\exp\D$, restoration multiplies the summand with old labels $i,j$ by
\[
 \sum_e\frac{\Prob(E=e\mid i,j)^2}{\Prob(E=e\mid i)}\in[1,B]
\]
by Cauchy--Schwarz and the separated-assignment bound. The same applies with the two layers exchanged. The total rim cost is $O(k^2 W/n)$.

Away from the omitted rims, compare the joint and marginal assignment probabilities before and after the cuts by revealing in bands at lateral distances $[r,2r)$ from the tile boundary, with $r=n,2n,4n,\ldots$. Each band fits in four strips, requiring $O(W/r)$ patches of diameter at most $r/10$ with an adjustment at bounded scales. Local comparison applies with common earlier pins, including any pins on the opposite layer. Summing over bands gives a cost $O(W/n)$ per tile. Because every term in $\exp\D$ is positive, uniform multiplicative bounds pass to the sum. The cut statistics add by independence, giving
\[
 |H_{kW}^b(n)-k^2H_W^b(n)|\le Ck^2W/n.
\]
After division by $(kW)^2$, comparison of widths $W$ and $V$ through their common multiple $WV$ proves the Cauchy criterion and the claimed error. A single cut from the bulk to a free cylinder uses the same rims and bands.

We will also use an interior variant. If both observations have thickness $O(n)$ and are at least $n$ inside the sides of a cylinder of width $W$, their statistics in the bulk and the cylinder differ by $O(W/n)$. No rim is needed. The same bands suffice because their patch sizes are at least of order $n$ and the thickness requires only a bounded number of extra pieces per patch.
\end{proof}
For later use, the same perimeter error after area normalization, $O(1/(Wd))$ for $W\ge8d$, holds for $W^{-2}\log\tr P^d$ at \emph{any} period $d\ge3$ by the same argument with the diagonal statistic $\sum_i\Prob(A=i,B=i)/p_i$ for translated patches. When restoring matching rim pieces, each old summand acquires the factor
\[
 \sum_e \Prob(E_0=e\mid i,i)
 \frac{\Prob(E_d=e\mid i,i,E_0=e)}{\Prob(E_d=e\mid B=i)}\in[B_0^{-1},B_0].
\]
The second layer marginal agrees with the first by stationarity. Here $B_0$ is a uniform comparison constant. This diagonal statistic is used only for the finite-width error.

\section{Convexity and the strict force comparison}\label{strict}
The quantities in Lemma~\ref{cut} become forces upon taking one forward difference. To check the pressure subtraction, tile the bulk by columns of side $W$. Removing their seams costs $O(W^{-1})$ in pressure per site, so $W^{-2}\log\lambda\to p_\infty$. The two terminal half weights omitted from $(T^d)_{+,s}$ are independent of $d$. Subtracting consecutive logarithms in \eqref{layer} therefore gives
\begin{align}
 -\Fac_{++}(d+\tfrac12)&=h_+(d)-h_+(d+1),&
 \Fac_{+-}(d+\tfrac12)&=h_-(d)-h_-(d+1).\label{dif}
\end{align}
In particular $q_{++}(d)-dp_\infty-h_+(d)$ and $q_{+-}(d)-dp_\infty+h_-(d)$ are independent of $d$. These constants are the same, since $q_{++}(d)-q_{+-}(d)=h_+(d)+h_-(d)$ by \eqref{layer}. This identifies the signed residual free energies after removal of the common surface term.
Put $u_d=q_{\per}(d)-dp_\infty$. Then $u_{2n}=h_p(n)$ for $n\ge2$ and $-\Fac_{\per}(d+\tfrac12)=u_d-u_{d+1}$. Positivity of the spectrum makes $W^{-2}\log\tr P^d$ nonnegative, decreasing and convex by the log-sum-exp formula. These properties pass to $u$.

For the fixed walls, convexity comes from comparing bridges of consecutive lengths. Write $a_d^s=(T^d)_{+,s}$. In the length-$d$ bridge with endpoints $+,s$, insertion of one layer gives
\[
 \frac{a_{d+1}^s}{a_d^s}=\E_{+,s;d}\frac{(T^2)_{+,X_1}}{T_{+,X_1}}.
\]
At $X_1=v$ the integrand is a positive linear combination of $e^{K(w-\mathbf1)\cdot v}$ and hence decreases with $v$. Now condition the bridge of length $d+1$ on $X_d$. Relative to the shorter bridge, the right endpoint has been lowered when $s=+$ and raised when $s=-$. Monotonicity in the boundary condition therefore makes $\log a_d^+$ convex and $\log a_d^-$ concave. With our choice of signs both residuals $h_+$ and $h_-$ are convex.

\subsection{Comparing the magnitudes}\label{comparison}
Convexity of the two residuals separately says little about their difference. We control it by varying two nonnegative fields $a,b$ in a finite ferromagnet without a background field. Write $Z(h)$ for the partition function in field $h$ and put $\Phi(a,b)=\log Z(a+b)+\log Z(a-b)$. The comparison of Klein and Yang \cite[Theorem~2.1(d), Corollary~2.2(b)]{KY} gives
\begin{equation}\label{ky}
 \partial_{a_i}\partial_{b_j}\Phi
 =\Cov_{a+b}(\sigma_i,\sigma_j)-\Cov_{a-b}(\sigma_i,\sigma_j)\le0 .
\end{equation}
We recall the argument because the same decomposition will be used with reflected spins. In two independent replicas $\sigma,\tau$ with fields $a+b,a-b$, the agreement set $D$ has weight $Z_D(2K,2a) Z_{D^c}(2K,2b)$, with induced bonds. Each partition factor is log-supermodular in its set. Indeed, pad absent vertices by isolated spins and switch on the fields and bonds inside the set. Griffiths' inequalities give nonnegative mixed derivatives of log partition in these parameters and nonnegative gains for the extra bonds in the union. The padding factors cancel in the lattice condition, which is preserved by complementation.

Given $D$, the two induced systems are independent. The conditional mean of $\sigma_i+\tau_i$ increases with $D$, whereas that of $\sigma_j-\tau_j$ decreases, again by Griffiths' inequalities. Their conditional covariance vanishes. Applying FKG to $D$ proves \eqref{ky} because the unconditional covariance of this sum and difference is precisely the difference of the two covariances there.

To pass from fields to fixed spins on sets $I,J$, write $C(I,J)=r_{+,+}r_{+,-}$ in zero field and consider the mixed increment
$\Phi(a,b)-\Phi(a,0)-\Phi(0,b)+\Phi(0,0)$.
Sending $a,b$ to positive infinity on $I,J$ gives $\log C$. Integrating \eqref{ky} shows $C\le1$ and $C$ decreases under enlarging either set. More precisely, for $I\subset I'$, $J\subset J'$ with $I',J'$ disjoint,
\[
 C(I',J') C(I,J)\le C(I',J)C(I,J').
\]
This inequality passes to the stationary cylinder by finite-volume limits. Take layers $-1,d+1$ and enlarge the two sets by adding layers $0,d$, respectively. Given full facing layers, the outer pins cancel from the normalized ratio by the Markov property. Writing $C_d$ for the layer product at separation $d$ gives $C_d C_{d+2}\le C_{d+1}^2$. Consequently
\[
 h_\Delta(d)=h_-(d)-h_+(d)=\lim_{W\to\infty} -W^{-2}\log C_d
\]
is nonnegative and convex as a function of $d$. Separately, both $G_\pm$ increase on enlarging either pin set by single-site conditional monotonicity.

\begin{prop}[Comparison at every coupling]\label{allK}
Let the zero-field film and bulk pressure be evaluated at the same coupling $0\le K<\infty$. For every $d\ge1$,
\[
  \Fac_{+-}(d+\tfrac12)\ge -\Fac_{++}(d+\tfrac12)\ge0 .
\]
The two nonnegative quantities and their difference are nonincreasing in $d$.
\end{prop}
\begin{proof}
For $K>0$ the preceding bridge and product arguments hold at each finite width, without the spatial estimates. The signed log ratios $H_W^+$, $H_W^-$ and their difference $H_W^--H_W^+$ are convex and tend to zero in the separation by mixing of the finite-state chain. Each therefore has nonnegative, nonincreasing forward drops. Divide the drops by $W^2$ and let $W\to\infty$ at fixed $d$. The Perron-vector terms cancel and $W^{-2}\log\lambda\to p_\infty$ at this coupling, giving the assertion. This passage uses only the increments, without requiring the existence of the individual surface free energies. For $K=0$ both forces vanish by direct counting.
\end{proof}

\subsection{An inequality at twice the separation}\label{folding}
We strengthen Proposition~\ref{allK} at every finite ferromagnetic coupling. For each $d\ge1$,
\begin{equation*}\tag{M}\label{mid}
 \mathcal R_d-\mathcal A_d\ \ge\ \mathcal R_{2d}+\mathcal R_{2d+1}.
\end{equation*}
This holds already at fixed transverse width with the same pressure subtraction in all four forces.

To see why two consecutive separations occur, let $p_d$ be the probability that the middle layer is entirely plus in a bridge with fixed opposite ends at $-d,d$. With $a_j^s=(T^j)_{+,s}$ as above, symmetry and the Markov property give
\[
 p_d=\frac{a_d^+a_d^-}{a_{2d}^-}.
\]
The end weights cancel. Thus $W^{-2}\log(p_{d+1}/p_d)$ equals the left side of \eqref{mid} minus its right side at width $W$. Increasing the half-length by one increases the denominator's bridge length by two.

\paragraph{Monotonicity of the middle event.}
In van Beijeren's comparison \cite[\S4, (6a), (7b)]{vB}, the covariance of a central spin with a reflected spin difference is nonpositive. Summing over the central layer and the reflected pairs at distance $d$, then integrating the central and antisymmetric fields up to pinning, gives the event comparison we need. We give the equivalent direct proof to make the treatment of the middle bonds explicit.

Begin with the longer bridge, oriented with the plus end at $d+1$. Fold the two halves onto layers $0,\ldots,d+1$. Let $D$ consist of the middle layer and the sites at which the two reflected spins agree. The outermost layer belongs to $D^c$. Represent a pair by its spin on the positive side and its membership in $D$. Conditional on $D$, the spins form two independent ferromagnets on the induced graphs of $D$ and $D^c$. The first has no field, the second has plus pins on the outermost layer. Edges between the two sets cancel. Each surviving bond has strength $2K$, except that bonds within layer zero have strength $K$ because they occur only once.

The law of $D$ is proportional to the product of the two partition functions. It satisfies the FKG lattice condition on the free membership variables by the induced-set argument of Section~\ref{comparison}, with the fixed outer pins represented by nonnegative fields. Let $E$ be the all-plus event on the middle layer and $B$ the event that the layers at $d,-d$ are respectively all plus and all minus. Given $D$, the probability of $E$ increases with $D$. Indeed the all-plus indicator expands into spin products with nonnegative coefficients, so Griffiths' inequalities apply when vertices and bonds are added. The conditional probability of $B$ is zero unless layer $d$ lies entirely in $D^c$. In that case it is the all-plus probability there in the second ferromagnet and decreases as $D$ grows. The two events are conditionally independent given $D$. Hence FKG gives
\[
 p_d=\Prob(E\mid B)\le\Prob(E)=p_{d+1}.
\]
For the first equality the new pins cut off the two outer layers. This proves \eqref{mid} at fixed width and hence in the area limit. For a single transverse site spin reversal followed by reflection gives $p_d=1/2$ at every $d$. Equivalently, the chain factors $1\pm(\tanh K)^d$ multiply to $1-(\tanh K)^{2d}$, giving equality. Compare \cite[(2.16), (2.21)]{RZ}.

\paragraph{The numerical factor.}
At criticality sum \eqref{mid} over all separations from $d$ onwards. The residuals in \eqref{dif} vanish at infinity by Lemma~\ref{cut}. The two terms on the right visit every separation starting at $2d$ exactly once, giving
\[
 h_-(d)-h_+(d)\ \ge\ h_-(2d).
\]
As soon as $d^2h_\pm(d)\to a_\pm$ with $a_+>0$, this yields
\[
 a_--a_+\ge\tfrac14a_-,\qquad \frac{a_-}{a_+}\ge\frac43 .
\]
This argument bounds the limit and does not establish a factor of $4/3$ at every separation.

\paragraph{A second proof of the summed bound.}
One can also use Ding, Song and Sun \cite[Theorem~1.1]{DSS}. In a symmetric cylinder fix opposite spins on the planes at $\pm d$. By reflection and spin reversal the central magnetization is odd in the middle-layer field $t$. Thus their inequality bounds it for $t\ge0$ by the magnetization without the pins at the same field. Integrating from zero to infinity gives $p_d\le\pi_+$ in the stationary limit. Indeed $\log(p_d/\pi_+)=H_W^+(d)-H_W^-(d)+H_W^-(2d)$ by \eqref{layer}. The pointwise bound \eqref{mid} uses the stronger comparison $p_d\le p_{d+1}$.

\paragraph{Strictness at fixed distance.}
For every $d\ge1$ and $0<K<\infty$ the area limit satisfies $\mathcal R_d>\mathcal A_d>0$. It suffices by \eqref{mid} and Proposition~\ref{allK} to prove positivity of $\mathcal A_d$. With cylinder pressure subtracted, $W^2$ times the attraction is
\[
 \log\frac{\Prob(X_0=+\mid X_d=+,X_{d+1}=+)}
               {\Prob(X_0=+\mid X_{d+1}=+)}.
\]
Use the Markov property in the numerator and \eqref{layer}. Expand both probabilities by revealing the sites of layer zero in the same order. For site $i$ condition on the earlier plus pins and on $X_{d+1}=+$. Pinning layer $d$ plus increases the probability of a plus spin at $(0,i)$ by at least the gain from pinning $(d,i)$ alone. This gain is at least the covariance of the two plus indicators. The increase of the log probability is at least as large as the probability increase.

Condition further on all spins outside the vertical segment joining these sites. The conditional means are increasing, so FKG bounds the original covariance below by the average conditional covariance. For each exterior configuration the conditional covariance is the determinant of the normalized two-by-two table of endpoint probabilities of a chain in fields bounded by $6K$. In the unnormalized table each field matrix has determinant one and each bond matrix has determinant $e^{2K}-e^{-2K}$. The chain partition function is at most $2^{d+1}e^{Kd+6K(d+1)}$. Thus each site contributes at least
\[
 (e^{2K}-e^{-2K})^d \big/ \big(2^{d+1}e^{Kd+6K(d+1)}\big)^2>0 .
\]
This bound survives area normalization and the width limit. It decays exponentially with $d$ and gives no critical power bound.

We now return to $K=K_c$. Since $h_-\ge h_+$ and $h_\Delta(d)\ge h_-(2d)$, it remains to obtain a lower bound of order $d^{-2}$ for $h_+$ to control all three wall residuals.

\subsection{A lower bound from two correlated blocks}
For a desired gap $n$ choose $R=\lceil n/\delta\rceil+R_0$ in the block estimate, so $m\ge n$. Translate the first block $I$ to end at layer zero. Its partner $J$ then starts at $2m+1\ge n$. Embedding the free cube well inside the stationary cylinder can only increase the cross moment by Griffiths' inequalities. The individual second moments grow by at most a constant factor, since the nonnegative squared sums are controlled by local comparison of the block marginals. Thus the spin sums $U,V$, each divided by its own standard deviation in the cylinder, are centred and satisfy $\E UV\ge c>0$ uniformly.

This correlation forces a gain even for the specific assignment that fixes both blocks plus. Indeed $|\E(U\mid\sigma_J)|\le\E(U\mid J+)$ by monotonicity and spin reversal. Since $\E V^2=1$, Cauchy--Schwarz gives $\E(U\mid J+)\ge c$. By Bayes' formula the likelihood ratio of the law on $I$ given $J+$ to its marginal is increasing. It has mean one, variance at least $c^2$ by testing against $U$, and maximum $r_{+,+}$. Its second moment is at most that maximum, which proves $r_{+,+}\ge1+c^2$.

\subsection{How the block estimate scales with the area}\label{packing}
The previous bound concerns one pair of blocks. To obtain a lower bound per area we must impose many such events while controlling the effect of the earlier ones. We first show that a sufficiently large buffer makes the relative error as small as we wish.
For any assignment event $E$ on a pair or one of its members, enclose it in successive cubic shells $S_j$ of doubling radii, starting with clearance of order $n$. Keep the shells away from free sides. The functions $f_j=\Prob(E\mid\sigma_{S_j})/\Prob(E)$ have mean one and $f_1$ is uniformly bounded. Each conditional law of $\sigma_{S_j}$ given $\sigma_{S_{j+1}}$ dominates $a>0$ times the law on $S_j$ in the free cube ending at $S_{j+1}$. This follows by conditioning the free cube on its boundary and using separated assignments. Spatial separation gives
\[
 f_{j+1}=\E(f_j\mid\sigma_{S_{j+1}}),\qquad
 \osc f_{j+1}\le(1-a)\osc f_j .
\]
Thus after a fixed number of shells, conditioning on any exterior event of positive probability changes the assignment probability by a factor in $[e^{-\epsilon},e^\epsilon]$. This relative bound applies to rare events.

For sufficiently large $W/n$, pack $k\asymp(W/n)^2$ pairs with disjoint buffers and reveal the pairs successively. On their unions the error in adding $G_+$ is at most $3k\epsilon$, since the logarithm involves one joint probability and two marginal probabilities. Choosing $3\epsilon<\log(1+c^2)/2$ preserves at least half the gain from each pair. We may now add the full layers $0,n$ and cancel the remaining pins behind those layers. The monotonicity of $G_+$ and Lemma~\ref{cut} give $h_+(n)\ge c'/n^2$. Combining this with the midpoint comparison and the upper bounds of that lemma yields
\begin{equation}\label{orders}
 h_+(n)\asymp h_\Delta(n)\asymp h_-(n)\asymp n^{-2}.
\end{equation}

For periodic boundaries work directly with the second moment in $\exp\D$. For one block pair let $P$ denote its joint law and $Q$ the product of its marginals. With $r=dP/dQ$ and $U,V$ as before,
\[
 \E_Q r^2\ge 1+c^2.
\]
Indeed $\E_Q[(r-1)UV]\ge c$ and $\E_Q[U^2V^2]=1$. For the next pair in a sequence of reveals, the conditional joint probability given all earlier pairs is at least $e^{-\epsilon}$ times its single-pair value. The product of its two conditional marginal probabilities, each conditioned only on earlier blocks on its own side, is at most $e^{2\epsilon}$ times its single-pair product. For each history the sum of squared new joint probabilities divided by the corresponding product probabilities is therefore at least $e^{-4\epsilon}(1+c^2)$. Factoring the history probabilities out of the sum and iterating gives $\D\ge k(\log(1+c^2)-4\epsilon)$ on the two block collections.

These collections lie in the past and future of layers $0,n$. They are obtained by separate stochastic maps of those layers with independent randomness. The density after such maps is the conditional expectation of the original density under the product law, so its second moment cannot increase. This proves $h_p(n)\asymp n^{-2}$ upon choosing $\epsilon$ small. Monotonicity of $u$ fills the odd periods.

\paragraph{From residuals to forces.}
The last step uses convexity to control local differences from estimates over much longer intervals. If $c/d^2\le v_d\le C/d^2$ and $v$ is convex, the backward drop per step to $\lfloor d/2\rfloor$ bounds $v_d-v_{d+1}$ from above. The forward drop per step to $Ad$ bounds it from below, where the integer $A$ is chosen so that $C/A^2<c/2$. Both bounds have order $d^{-3}$. If in addition $d^2v_d\to a$, use secants to $\lfloor(1\pm\epsilon)d\rfloor$ instead. After multiplication by $d^3$ the two secant bounds squeeze the scaled forward drop to $2a$ as $\epsilon\downarrow0$.

Applying the order argument to $h_+,h_-,u$ and $h_\Delta$ proves all four inverse-cube bounds in Theorem~\ref{main}. To obtain a uniform factor $1+\delta>1$ at every separation, choose $d_0$ so that $\mathcal R_d-\mathcal A_d\ge c d^{-3}$ and $0<\mathcal A_d\le C d^{-3}$ for $d\ge d_0$. Proposition~\ref{allK} makes both $\mathcal A_d$ and $\mathcal R_d-\mathcal A_d$ nonincreasing. Thus $\mathcal A_d>0$ also for $d<d_0$, and we may take
\[
 \delta=\min\left\{c/C,\ (\mathcal R_{d_0}-\mathcal A_{d_0})/\mathcal A_1\right\}>0 .
\]

\section{Comparison of different lattice scales}\label{noise}
It remains to show that $n^2h_b(n)$ has a limit. We compare two meshes by measuring the same physical regions at the same noise level. The measurement must be precise enough to preserve information about the walls, yet coarse enough that its law is stable when the lattice spacing changes. The two properties below express these requirements.

\subsection{Observation properties for the limit}
In the infinite-volume critical free state define $\phi_n$ on each cell $z/n+[0,1/n)^3$ to be $b_n\sigma_z$, where $b_n>0$. On a bounded region observe $Y=\mathcal W+\sqrt t\,\phi_n$, with $\mathcal W$ Gaussian white noise independent of the spins. Disjoint interiors give independent noise. We require both properties below for the same choice of normalization.
\begin{description}
\item[Observation convergence.] For every fixed finite union of boxes and fixed $t>0$, the data laws are Cauchy in total variation on the same observation space.
\item[Screening.] Surround a compact square plate on all sides by a fixed box shell with positive clearance. Fix a bounded remote region beyond the shell at positive distance from it. For every $\eta>0$, all sufficiently large fixed $t$ and then all sufficiently large $n$,
\begin{equation}\label{shield}
 \E_n|\Cov_n(F,L'\mid Y_{\rm shell})|\le\eta
\end{equation}
for spin tests on the plate and in the remote region with $\E_n|F|,\E_n|L'|\le1$. The threshold may depend on the geometry and $t$ but is uniform over the tests and their finite, possibly mesh-dependent supports.
\end{description}
Huang \cite[Theorem 1.1 and Lemma 15.4]{H} gives the first property with his normalization (1.1). Take the observation function $q$ equal to $\sqrt t$ on the union of boxes and zero elsewhere. Convergence of the densities in $L^2$ along convergent subsequences and uniqueness of the field limit give the assertion. For \eqref{shield} see (15.22) and the ensuing mean bound from (15.17) in the proof of his Lemma 15.7. It is important to use the observations \emph{before} binning. Section~\ref{alternative} proves the two properties from another set of inputs.

\subsection{Transporting all assignment ratios at once}
Following the proof of Huang's Theorem~16.5 \cite{H}, we approximate each assignment ratio by two predictions. The important feature of \eqref{poster} is that the error is uniform over the labels. This will allow us to compare a single fixed wall assignment as well as a sum over all assignments.
Fix an integer $L\ge10$ and $0<\rho<1/8$. Use the plates $\{0,1\}\times [0,L]^2$ in macroscopic units, taking $Ln$ sites per side on each plate at mesh $1/n$ by omitting the upper edges. Write $A,B$ for the two spin sets. Use disjoint box shells at maximum-norm distances between $\rho/4$ and $\rho/2$ from each closed plate, enclosing its edges as well. Choose $t$ for \eqref{shield} on both shells. Let $Y_A,Y_B$ denote their data, and set
\[
 F_i=\ind_{\{A=i\}}/p_i,\quad L_j=\ind_{\{B=j\}}/q_j,\qquad
 f_i(Y_A)=\E_n(F_i\mid Y_A),\quad g_j(Y_B)=\E_n(L_j\mid Y_B).
\]
The two posterior families have mean one and lie between $B_0^{-1}$ and $B_0$ for $B_0=B_0(L,\rho)$. Indeed condition first on all spins touched by the respective collar. Their distance from the plate is bounded below in macroscopic units, so separated assignments apply. The posterior averages preserve the bounds. We have identically $\sum_i p_i f_i=\sum_j q_j g_j=1$.

By \eqref{shield}, replacing $F_i$ in $\E_n F_i L_j$ by $f_i$ costs at most $\eta$. For the second replacement, average $f_i$ over its own independent noise given the spins. The result is a nonnegative test of mean one on the first collar, remote from the second. Thus
\begin{equation}\label{poster}
 \sup_{i,j}|r^{(n)}_{ij}-\E_n f_i(Y_A)g_j(Y_B)|\le 2\eta.
\end{equation}
We can now change the lattice while keeping the predictors fixed. Evaluate $f_i,g_j$, still constructed on mesh $1/n$, on readings from mesh $1/m$. With $M_{ij}=\E_m f_i g_j$, $u_i=\E_m f_i$ and $v_j=\E_m g_j$, total variation convergence gives
\[
 |M_{ij}-r^{(n)}_{ij}|\le 2\eta+o(1),\qquad
 |u_i-1|+|v_j-1|=o(1)
\]
as $m,n$ tend independently to infinity at fixed $L,\rho,t$. The bounds on each test are uniform in the size of the alphabet.

\paragraph{The two boxes on the receiving lattice.}
To compare a statistic on the original plates with one on mesh $1/m$, we must include every spin that contributes to the readings on each shell. On this second lattice the plate positions are $0$ and $m$ in units of bonds. For an integer $\lceil\rho m\rceil\le s<m/2$ take the two boxes $A'=Q_s(0)$ and $B'=Q_s(m)$, where
\[
 Q_s(a)=\big([a-s,a+s]\times[-s,Lm-1+s]^2\big)\cap\Z^3.
\]
Every cell meeting the corresponding shell in positive volume has its index in this box. The two sets are disjoint, so each reading uses only its own box and independent noise. The facing sides lie in layers $s$ and $m-s$, separated by $m-2s$ bonds (Figure~\ref{fig:mesh}). The plates themselves stay in place. We enlarge only the sets of spins available to bound their statistics.

\paragraph{The wall statistics.}
Given the data on one collar, the likelihood at mesh $1/n$ tilts the spins by fields $\sqrt t\,b_n$ times the integrals of the data on the cell intersections. The quadratic term is constant since $\sigma_z^2=1$. Hence we may use versions on every finite vector of readings, with $f_+$ and $g_+$ increasing and $g_-$ decreasing in the integrals by FKG. The formulas and uniform bounds hold at every such vector. At mesh $1/m$ these integrals have signal terms with nonnegative overlap volumes. Averaging over the two independent noises therefore produces functions of the two sets of $m$-spins with the same monotonicities.

For positive increasing weights on two disjoint sets the normalized expectation of their product is bounded above by the $++$ ratio. To see this, condition the first weight on the second set. Its conditional mean is largest at the all-plus configuration there. By Bayes' formula the remaining factor is bounded by maximizing the conditional probability of this plus event over the first set, again at all plus. If the second weight is decreasing, the lower bound comes from conditioning the first weight on all minus at the second set and then minimizing the probability of this minus event at all plus on the first set. Thus
\[
 M_{++}/(u_+v_+)\le r^{(m)}_{++}(A',B'),\qquad
 M_{+-}/(u_+v_-)\ge r^{(m)}_{+-}(A',B').
\]
Separated assignments bound the original ratios away from zero at fixed $L$. Taking logs, each source $G_\pm$ is at most its receiving value plus $O_{L,\rho}(\eta)+o(1)$ for small enough $\eta$.

\paragraph{The periodic statistic.}
Independently sample two labels given their respective data on mesh $1/m$ with probabilities $p_i f_i$ and $q_j g_j$. This uses separate stochastic maps of $A'$ and $B'$. Their joint probabilities are $p_i q_j M_{ij}$ and their marginals $p_i u_i$, $q_j v_j$. Test the new density against $r_{ij}^{(n)}$. By data processing and $z^2\ge 2zr-r^2$, 
\[
 e^{\D_m(A',B')}\ge
 \sum_{ij}p_i q_j\left(2M_{ij}r_{ij}^{(n)}-u_i v_j(r_{ij}^{(n)})^2\right)
 = e^{\D_n(A,B)}+O_{L,\rho}(\eta)+o(1).
\]
The weights $p_i q_j$ sum to one. In particular no error is multiplied by the number of assignments. Both original moments $e^{\D_m},e^{\D_n}$ are at least one. The logarithm is 1-Lipschitz there, giving the same one-sided comparison in logs.

\subsection{Recovering every target separation}
A comparison along a sparse subsequence could miss oscillations. We therefore specify the receiving mesh in terms of an arbitrary target separation $k$. For the chosen integer $L\ge10$, set $\rho=1/(2L)$. Given $k\ge4L$, take
\[
 s=\lfloor k/L\rfloor,\qquad m=k+2s.
\]
Then $\rho m<(s+1)/2+s/L\le s$, so the boxes contain the observations. Figure~\ref{fig:mesh} shows why we start with plates $m$ bonds apart. Extending each box by $s$ bonds towards the other leaves exactly $k=m-2s$ bonds between their facing layers. We also have $k\ge m/2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\col/\name/\boxname in {0/sea/A/A',9/rust/B/B'}{
 \begin{scope}[shift={(\x,0)}]
 \fill[\col!4] (-1.52,-1.34) rectangle (1.52,1.34);
 \draw[\col!68,thin] (-1.52,-1.34) rectangle (1.52,1.34);
 \fill[\col!24,even odd rule] (-.93,-1.08) rectangle (.93,1.08)
   (-.49,-.80) rectangle (.49,.80);
 \draw[\col!85] (-.93,-1.08) rectangle (.93,1.08);
 \draw[\col!85] (-.49,-.80) rectangle (.49,.80);
 \draw[line width=1.8pt,\col] (0,-.55)--(0,.55);
 \node[\col] at (0,1.61) {Box $\boxname$};
 \draw[ink!60,thin] (0,-1.45)--(0,-2.16);
 \end{scope}
}
\foreach \x in {1.52,7.48} \draw[ink,densely dashed,thick] (\x,-1.60)--(\x,1.62);
\foreach \x in {1.52,7.48} \draw[ink!60,thin] (\x,-1.60)--(\x,-2.16);
\foreach \x/\name in {0/0,1.52/s,7.48/{m-s},9/m}
 \node[ink,below] at (\x,-2.15) {$\name$};
\draw[ink,{Stealth}-{Stealth}] (0,-1.92)--(1.52,-1.92) node[midway,above] {$s$};
\draw[ink,{Stealth}-{Stealth}] (7.48,-1.92)--(9,-1.92) node[midway,above] {$s$};
\draw[ink,{Stealth}-{Stealth}] (1.52,-1.92)--(7.48,-1.92) node[midway,above] {$k=m-2s$};
\draw[ink!60] (0,1.92)--(0,2.24) (9,1.92)--(9,2.24);
\draw[ink,{Stealth}-{Stealth}] (0,2.12)--(9,2.12) node[midway,fill=white,inner sep=3pt] {Plate separation $m$};
\node[ink] at (4.5,.84) {Facing layers};
\draw[ink!85,-{Stealth}] (3.15,.84)--(1.58,.84);
\draw[ink!85,-{Stealth}] (5.85,.84)--(7.42,.84);
\node[ink] at (4.5,0) {Plates};
\draw[ink!75,-{Stealth}] (3.80,0)--(.07,0);
\draw[ink!75,-{Stealth}] (5.20,0)--(8.93,0);
\node[ink] at (4.5,-.83) {Observation shells};
\draw[ink!75,-{Stealth}] (2.72,-.83)--(.73,-.60);
\draw[ink!75,-{Stealth}] (6.28,-.83)--(8.27,-.60);
\end{tikzpicture}
\caption{A section through the two boxes on mesh $1/m$. The thick segments are the original plates and the darker bands are the regions observed through noise. The dashed layers separate the two boxes. Coordinates below the diagram count lattice bonds. The distance between the layers in macroscopic units is $k/m$. Shell thickness is exaggerated and the plates are shortened.}\label{fig:mesh}
\end{figure}

We now account for the perimeters in this comparison. On the first lattice the two bulk plates have side $Ln$, so Lemma~\ref{cut} gives error $O(L)$. On the second lattice put the two boxes into a free cylinder of width $(L+4)m$. Their transverse side is $Lm+2s$, leaving at least $m$ sites of clearance on either side, and their normal span is $2s<m$. The interior comparison of Lemma~\ref{cut} therefore also costs $O(L)$ with constant independent of $L$.

For $G_\pm$ add the full facing layers and cancel the outer pins by the Markov property. For $\D$ apply data processing from these layers to the two outer regions. The layers are exactly $k$ bonds apart. Writing $x_n=n^2h_b(n)$ for any one of the three statistics, a final application of Lemma~\ref{cut} gives
\begin{equation}\label{key}
 L^2 x_n\le \left(\frac{(L+4)m}{k}\right)^2 x_k+C L
 \qquad(n,k\ge N_L).
\end{equation}
Indeed, for each fixed $L$ choose the screening accuracy so that the error from the posterior comparison is at most one, then fix $t$ and take both meshes sufficiently fine. For these fixed parameters the observation laws converge in total variation, so a single threshold works for every pair of mesh indices above it. Since $m\ge k$, increasing $N_L$ suffices for both meshes. Only the area and perimeter estimates contribute to $C$, independently of $L$.

Since $(L+4)m/k\le L+8$ and $0\le x_k\le B$ for an absolute $B$, we have
\[
 x_n-x_k\le(24B+C)/L .
\]
The same construction works with $n$ and $k$ interchanged. Taking $L$ arbitrarily large proves the Cauchy criterion, although the proof supplies no rate for $N_L$. Denote the limits for $+,-$ by $a_+,a_-$, and put $a_p=4\lim_n n^2 h_p(n)$ because the period in \eqref{layer} is $2n$. Monotonicity of $u$ brackets odd periods by adjacent even periods. Equation~\eqref{orders}, the periodic lower bound and the secant argument now give the four positive limits. Section~\ref{folding} now gives $a_-/a_+\ge4/3$. Appendix~\ref{strictfour} uses the additional bulk inputs to exclude equality.

\paragraph{Comparison of bulk models.}
The source and receiver can be different models satisfying the same structural, order, area and screening hypotheses. If their fixed-precision data have the same limits in common isotropic length units, the proof gives \eqref{key} in both directions and hence equal amplitudes. Verifying this matching for other bulk models is a separate question.

\section{A second proof of convergence and screening}\label{alternative}
The comparison in Section~\ref{noise} uses two properties of the noisy spin field. At fixed precision the observations must have nearly the same law on fine meshes. At high precision the observations in a shell must also explain nearly all the dependence between the spins on its two sides, even for assignments of very small probability. We prove these statements in turn.

The inputs in this section come from Chang, Liu, Ma and Xu \cite{I,II,Source} and the alternative proof of the separated-assignment bound in \cite[Appendix A]{K}. We follow Huang's replica and colouring argument \cite[Lemma~15.3]{H} and his use of extreme assignments \cite[Lemmas~15.2 and 15.7]{H}. This route uses his ideas without requiring a theorem from \cite{H}.

\subsection{The bulk field and its pair kernel}
Write $G(x)=\E\sigma_0\sigma_x$ and $g(r)=G(re_1)$ for integers $r\ge1$. With the normalization $b_n=z(1/n)$ of \cite[(2.2), Theorem~2.1(1),(3)]{II}, the grid sums
\[
 L_n(f)=b_n n^{-3}\sum_{z\in\Z^3}f(z/n)\sigma_z
\]
converge jointly in law and mixed moments for smooth compactly supported tests. The limiting pair density is continuous and strictly positive away from coincidence. We shall also use the comparability of $G(x)$ with $g(r)$ at distances comparable to $r$, the monotonicity of $g$ and the estimate
\begin{equation}\label{pairpower}
 g(r)\le C(R/r)^p g(R)\qquad(1\le r\le R)
\end{equation}
for some $1<p<3/2$. These follow from \cite[(3.1), Theorem~2.11]{I}, \cite[(3.4)]{II} and \cite{Source}, \src{UniqueCFT/Lattice/BubblePower}{axial\_lower\_power}. The exponent $p$ bounds ratios between scales. We need no asymptotic formula for $g$.

Consider two nonzero, nonnegative smooth functions supported in separated balls. Their lattice covariance is comparable to $b_n^2g(n)$ by Riemann summation, and its limit is positive and finite. It follows that $b_n^2g(n)\asymp1$. The piecewise constant field $\phi_n$ of Section~\ref{noise} therefore has covariance kernel $C_n$ satisfying, on any bounded cube $B$,
\[
 0\le C_n(x,y)=\E[\phi_n(x)\phi_n(y)]\le C_B |x-y|^{-p}.
\]
For cells within a bounded number of lattice steps this uses $b_n^2\le C n^p$, including when both points lie in the same cell.

Integrating the bound in either variable and using $2|uv|\le u^2+v^2$ yields $\E|\langle\phi_n,f\rangle|^2\le C'_B\|f\|_2^2$. For smooth tests supported in the interior, replacing $f$ by its sampled value on each cell thus costs $o(1)$ in mean square. This identifies the limit of $\langle\phi_n,f\rangle$ with that of $L_n(f)$. Approximation in $L^2(B)$ extends convergence in law and of second moments to every finite family of square-integrable tests, defining the corresponding limiting variables by mean-square completion.

We need the stronger assertion that $C_n$ converges in $L^2(B^2)$. The link between convergence of averages and pointwise convergence is the classical coordinate monotonicity of the Ising pair function \cite[Theorem~3.1]{Heg}, \cite[\S5.1]{ADC}. For completeness, to increase one nonnegative coordinate of $x$ by one, reflect in the plane halfway between $x$ and its new position. The origin and $x$ lie on the same side. For this reflection $\theta$,
\[
 \E[(\sigma_0-\sigma_{\theta0})(\sigma_x-\sigma_{\theta x})]
   =2[G(x)-G(\theta x)]\ge0 .
\]
Indeed, in a symmetric free box, conditioning on the reflected pairs that disagree leaves a zero-field ferromagnet on the disagreement sites. Bonds crossing the reflection plane between partners contribute constants under this conditioning. Griffiths' inequality gives the sign, which survives exhaustion.

For almost every $x,y$ all three coordinate displacements are nonzero. We can bound $C_n(x,y)$ above by an average over two small boxes with strictly smaller absolute displacements in every coordinate, and below by an average with strictly larger displacements. The strict inequalities persist after rounding for sufficiently fine meshes. Each average converges by the preceding $L^2$ test argument. As the boxes approach $x,y$ and shrink, continuity makes both bounds tend to the same value. This proves pointwise convergence almost everywhere, and $2p<3$ gives the asserted norm convergence by domination.

\subsection{Convergence of the noisy observations}
The Gaussian observation law has a useful second-moment identity. Let $p_n$ be its density on $B$ with respect to white noise $\gamma$, realized in a common countable orthonormal basis of $L^2(B)$. Given the spins, the observation is a Gaussian shift by $\sqrt t\,\phi_n$. These shifts span a finite-dimensional space at each mesh. Integrating the product of two shift densities, then averaging the spins, gives
\[
 \langle p_n,p_m\rangle_{L^2(\gamma)}
   =\E e^{tZ_{nm}},\qquad
 Z_{nm}=\langle\phi_n,\phi'_m\rangle_{L^2(B)},
\]
where the spin fields are independent copies, including when $n=m$. To prove that the densities are Cauchy, it suffices to show that the right side tends to a common limit as $n,m\to\infty$ independently.

\paragraph{Finite-dimensional approximation.}
Let $P$ project onto the first vectors of a fixed complete orthonormal basis and write $Q=1-P$. Expanding the second moment in this basis and using independence gives
\[
 \E\big|Z_{nm}-\langle P\phi_n,P\phi'_m\rangle\big|^2
   = \langle QC_nQ,QC_mQ\rangle_{\rm HS}.
\]
Here the kernels act as integral operators. Their relative compactness in Hilbert--Schmidt norm makes the right side tend to zero uniformly in $m,n$ as the rank increases. At fixed rank the two finite vectors converge jointly to independent copies, so every bounded continuous test of their inner product has a common limiting expectation.

\paragraph{Controlling the exponential.}
A bounded test by itself does not control the tails of the exponential. For every fixed $t>0$ we claim
\begin{equation}\label{integrable}
 M:=\sup_{n,m\ \mathrm{large}}\E e^{2t Z_{nm}}<\infty .
\end{equation}
First restrict the overlap to a small cube $D$ of side $a$ and call the result $Z_D$. Its odd moments vanish by reversal of one copy. The zero-field pairing bound for Ising moments \cite[\S3.1]{I} and Cauchy--Schwarz give
\[
 \E Z_D^{2j}\le ((2j-1)!!)^2
 \big(\|C_n\|_{L^2(D^2)}\|C_m\|_{L^2(D^2)}\big)^j .
\]
To see the pairing bound, take a current with the prescribed marks and an independent sourceless current \cite{ADC}. The component of the first mark contains another mark. A union bound over the partner followed by switching those two marks gives the recursion by pairs. Repeated sites can first be paired at the same vertex. For each pairing the variables of the different pairs are disjoint, so its kernel on $D^{2j}$ has norm $\|C_n\|_{L^2(D^2)}^j$ for the first copy and likewise for the second. Since each pair-kernel norm is at most $C_Ba^{3-p}$ and $((2j-1)!!)^2\le(2j)!$, the even series bounds $\E e^{sZ_D}$ by two for any prescribed strength $s$ once $a$ is small enough.

Partition $B$ into such cubes, choosing $a$ for strength $s=2tq$ with $q=8$. Colour them by the parity of their three indices. Cubes of one colour are at least a side length apart, so for sufficiently fine meshes their cell supports have gaps of at least $a/2$ in either replica. Revealing one cube at a time, the separated-assignment bound compares their joint spin law to the product of their marginal laws, at a constant factor per cube in each replica. The number of cubes is fixed before $n,m$ tend to infinity. The local exponential bounds therefore control each colour class, and H\"older's inequality over the eight classes proves \eqref{integrable}.

\paragraph{Passing to the limit.}
For $A>0$ the function $b_A(x)=\min(e^x,A)$ is bounded and $A$-Lipschitz. With $X=tZ_{nm}$ and $X_P=t\langle P\phi_n,P\phi'_m\rangle$, we have
\[
 \left|\E e^X-\E b_A(X_P)\right|
 \le M/A+A\big(\E|X-X_P|^2\big)^{1/2}.
\]
Choose $A$ large and then the rank large. The remaining bounded test has a common limit for every pair of indices tending to infinity. The same is therefore true for $\E e^{tZ_{nm}}$, including along the diagonal. Expanding $\|p_n-p_m\|_2^2$ now proves convergence in $L^2(\gamma)$ and hence in total variation. Restricting observations to a finite union of boxes within $B$ can only decrease total variation.

\subsection{Local screening from the formal sources}
We turn to the second observation property. The estimate available from \cite{Source} concerns a small patch surrounded by a fully observed annulus. We state precisely the version needed here before assembling such patches into a separator around a plate.

At finitely many sites observe $Y_i=s_i\sigma_i+W_i$ with independent standard normal $W_i$. Put $V(\ell)=\ell^3 g(\ell)$ for integers $\ell\ge1$. Let $P$ be a patch in a cube of radius $d$, and $T$ any finite spin set outside the concentric open cube of radius $5d$. Suppose that
\[
 V(\ell)s_i^2\le8\quad\text{at every observed site},\qquad
 V(\ell)s_i^2\ge1\quad\text{throughout the annulus }[2d,4d].
\]
The annulus is observed in full. Fix a positive integer $N$. For all sufficiently large $d,\ell$ there is a nonnegative function $e(Y)$ with $\|e\|_2\le C_N(\ell/(5d))^N$ under the actual observation law such that
\begin{equation}\label{local}
 |\Cov(F,G\mid Y)|\le e(Y)\E(F\mid Y)\E(|G|\mid Y)
\end{equation}
for every nonnegative test $F$ on $P$ and every spin test $G$ on $T$. Crucially, a single $e$ works for all tests on the chosen supports.

This is \src{StressTensor/Local/Screen/Main}{exists\_screened} with $r=d,R=5d,k=5,c=1,A=8$ and the chosen $N$. The definitions \src{StressTensor/Local/Screen/Basic}{Screened} and \texttt{RelativeBound} give \eqref{local} after division by the square of the positive likelihood integral. The source requires the lower signal bound only at sites with all three coordinates even. Its signal and variance conventions are \src{StressTensor/Affine/Signal}{rawSignal} and \src{UniqueCFT/Lattice/Overlap/Scale}{varianceScale}.

To apply this estimate to the shell readings, divide the reading on each cell intersection of positive volume by the square root of that volume. The remaining Gaussian coordinates are independent pure noise. A full cell has $s^2=t b_n^2/n^3$ and partial cells have no larger squared coefficient. Since $V(n)s^2\asymp t$, for large fixed $t$ we may take the first integer $\ell\le n$ with $V(\ell)s^2\ge1$. At fixed $t$ we have $\ell\to\infty$ because $s^2=O(t n^{p-3})$. At the first crossing, monotonicity of $g$ gives
\[
 V(\ell)s^2\le\big(\ell/(\ell-1)\big)^3\le8,\qquad
 (\ell/n)^3\le V(\ell)/V(n)\le C/t
\]
for $\ell\ge2$. The upper signal bound now holds everywhere. To ensure the lower bound we place the entire cell of each site in the annulus inside the observed shell.

\subsection{From local screening to a shell around the plate}
Fix the plate, its shell and a positive clearance between the shell and a bounded remote region. Let $F_i,L_j$ denote assignment indicators at the two ends divided by their respective prior probabilities. For each positive integer $q$ we prove
\begin{equation}\label{rapid}
 \left\|\max_{i,j}|\Cov(F_i,L_j\mid Y_{\rm shell})|\right\|_2
       \le C_q t^{-q}
 \qquad(t\ge t_q,\ n\ge n_q(t)).
\end{equation}
The maximum is inside the norm. The constants and thresholds may depend on the fixed geometry but are uniform over finite supports in the two regions, even if they vary with the mesh. The power bound concerns observation precision $t$ and gives no rate in $n$.

\paragraph{A separator of finitely many patches.}
Inside the observed shell choose the vertex boundary of the plate thickened to the middle of the shell. Partition this separator into disjoint patches, each contained in a cube of radius $d=\lfloor\alpha n\rfloor$ centred on the separator. For the shells of Section~\ref{noise} the separator is at distance $3\rho/8$ up to rounding. Taking $\alpha=\rho/80$ gives $5\alpha=\rho/16<\rho/8$. Thus the cubes of radius $5d$, including the full cells of their sites, lie inside the shell and meet neither end for large $n$. The number of patches is bounded in terms of the geometry alone.

For each patch $a$ apply \eqref{local} to the same full observation region, with the first end as the remote set and $N=3q$. The scale choice above and $5d\ge c_\alpha n$ give
\[
 \|e_a\|_2\le C_q(\ell/(5d))^{3q}\le C_{\alpha,q}t^{-q}.
\]
The issue is how to use these estimates while revealing the separator. The local theorem is applied to the original posterior, before any patch is pinned. We handle the earlier reveals by averaging.

Fix the readings $y$ and write $\E_y$ for posterior expectation. Given any pins on the separator, the conditional means of $F_i,L_j$ lie in $[B_0^{-1},B_0]$ for a constant depending only on the geometry. Indeed, condition first on the spins of the entire observation region. The readings then give no further information. Apply the separated-assignment bound with the shell sites as the bounded-diameter side and either end as the other side, then average. The likelihood merely adds real site fields, so the positive posterior marginals satisfy the FKG lattice condition by finite-volume marginalization and passage to the limit. The finite marginalization follows from the four functions theorem \cite{AD}.

\paragraph{Averaging over earlier reveals.}
Let $X$ record the earlier patches and $V$ the current patch. Take $U=F_+$ or $U=-F_-$ so that $U$ is increasing. For the two constant assignments $u=\pm$ put $m_u(x)=\E_y[U\mid X=x,V=u]$. Then
\[
 \E_y[m_+(X)-m_-(X)]\le
 \E_y[U\mid V=+]-\E_y[U\mid V=-]\le 2 B_0 e_a(y).
\]
For the first inequality both $m_u$ are increasing, whereas $\Prob_y(V=+\mid X)$ increases and $\Prob_y(V=-\mid X)$ decreases. Association for $X$ therefore compares each average to the corresponding conditional mean after division by the patch probability. For the second inequality apply \eqref{local} to each patch indicator and $U$. The patch probability cancels, even when it is very small.

A four-spin example explains the need for the average. Join a central spin to three leaves with $e^{2K}=3$ on each bond. Give the first two leaves field $\tfrac12\log9$ and the other spins zero field. As the third leaf changes sign, the range of the central plus probability is $147/494$ after summing out the first two leaves. Pinning those leaves to opposite signs increases the range to $1/2$, although the average over the earlier pins is only $201/812$.

\paragraph{From the extreme assignments to all assignments.}
Fix $X=x$. Write $f(u),g(u),h(u)$ for the conditional means of $F_i,F_+,F_-$ at patch configuration $u$. If $u\le v$, the FKG lattice condition for the joint law of patch and first end gives
\[
  \frac{h(v)}{h(u)}\le \frac{f(v)}{f(u)}\le\frac{g(v)}{g(u)}.
\]
Indeed the likelihood ratio for the two patch configurations is increasing in the end assignment, and the factors in Bayes' formula that normalize this ratio are common to all three assignments. For arbitrary $u,v$, split $f(v)-f(u)$ at the bottom patch $-$. Comparing the upward step to $g$ and the downward step to $h$, and using the uniform bounds on the conditional means, gives
\[
 f(v)-f(u)\le B_0^2\{g(v)-g(-)+h(-)-h(u)\}
 \le B_0^2\{g(+)-g(-)+h(-)-h(+)\}.
\]
Interchanging $u,v$ bounds the absolute difference. Since the previous conditional mean is a convex combination over the patch, this also controls its change on revealing $V$.

Let $\Delta_a F_i$ and $\Delta_a L_j$ be the increments of the two conditional means. Averaging over $X$ now gives $\E_y|\Delta_a F_i|\le4B_0^3e_a(y)$, while $|\Delta_a L_j|\le2B_0$. Given the whole separator the ends are independent because the likelihood factors over interior, separator and exterior. Orthogonality of martingale increments at different steps therefore gives
\[
 \max_{i,j}|\Cov_y(F_i,L_j)|
 =\max_{i,j}\left|\sum_a\E_y[(\Delta_a F_i)(\Delta_a L_j)]\right|
 \le 8B_0^4\sum_a e_a(y).
\]
All dependence on the two assignments has disappeared from the right side. The triangle inequality in $L^2$ proves \eqref{rapid}. Every finite spin test is a linear combination of normalized assignment indicators whose coefficients have absolute sum equal to the prior $L^1$ norm of the test. Expanding both tests thus proves \eqref{shield}.

\section{Changing the surfaces while keeping the bulk fixed}\label{wall}
A surface field of finite strength is often described by shifting the effective position of the wall \cite[(30)--(32)]{HasShift}. Vasilyev, Macio\l ek and Dietrich \cite[p.~8]{VMD} apply this picture to forces. We give a sufficient condition under which two hard-wall separations, four lattice steps apart, bound the residual for a film in finite fields. Convexity then transfers the leading force amplitude without an expansion in an extrapolation length. Related comparisons for imperfect surfaces concern the magnetization \cite{Diehl}. Biased walls carrying both signs, studied numerically in \cite{Random}, lie outside the result.

Keep the bulk coupling fixed at $K_c$ and sum over each terminal layer. The bonds within this layer have coupling $J\ge0$, the field is $s h$ with $s\in\{+1,-1\}$, and the bonds leaving the layer retain coupling $K$. Allow the two ends to have different parameters and set
\[
 D_J=4|J-K|,\qquad b_K(x)=\operatorname{arctanh}(\tanh K\tanh x).
\]
\begin{prop}\label{surface}
Suppose each face satisfies
\[
 h\ \ge\ D_J+b_K(K+D_J+4J).
\]
Then each signed force has the same order, and under the observation hypotheses the same limiting amplitude, as for hard walls with those signs. For $J=K$ the sufficient condition is $h\ge b_K(5K)<K$.
\end{prop}
\begin{proof}
Write $v_s(u)=\exp((J-K/2)H(u)+s h\sum_i u_i)$ and $\ell_s=v_s/\psi$. The physical partition function with these two wall vectors is $v_A^\top T^d v_B$ for $d\ge1$. Thus
\[
 R_d=\frac{\E_\pi[\ell_A(X_0)\ell_B(X_d)]}
 {\E_\pi\ell_A\,\E_\pi\ell_B}
\]
has logarithmic increments equal to physical log increments minus $\log\lambda$.

We verify that $\ell_+/(P^2\ind_+/\pi_+)$ is increasing and $P\ell_+/\ell_+$ decreasing, where $\ind_+$ indicates the all-plus layer. Up to constants these ratios are respectively $v_+(u)/(T^2)_{u,+}$ and $(Tv_+)_u/v_+(u)$. Strip the factor $\exp(KH(u)/2)$ from the two transfer expressions. The remaining sums over $w$ have exponent
\[
 J' H(w)+h'\sum_i w_i+K u\cdot w
\]
with $(J',h')=(K,K)$ for $T^2$ and $(J,h)$ for $Tv_+$. When $u_i$ flips upward, half the log increment of the sum is at most $b_K(h'+4J')$. In fact, for fixed other $w$ the local field without $K u_i$ is $x\le h'+4J'$, and the ratio after summing $w_i$ is $\cosh(x+K)/\cosh(x-K)=\exp(2b_K(x))$. The bound survives summation. The corresponding half increment in $v_+$ after stripping is at least $h-D_J$. If $h\ge D_J+K$ this dominates both bounds. Otherwise use $K+D_J+4J\ge5K$ and $h+4J\le K+D_J+4J$. This proves both assertions. Reversal gives the opposite orders for minus.

The transition preserves increasing functions by conditioning the ferromagnetic chain. Thus $P^2\ind_+$ is increasing and so is $\ell_+$. Conditioning on the two endpoint sets as in Section~\ref{noise} bounds the signed log of $R_d$ above by the hard statistic at gap $d$. For the reverse comparison replace the normalized wall weights one at a time by $P^2\ind_s/\pi_s$. The marginal with this latter tilt is associated, being the law of a layer conditioned on a fixed layer two steps away. The relative weight is increasing for plus and decreasing for minus. The conditional expectation of the other endpoint weight has the monotonicity of that endpoint. FKG therefore lowers the like ratio and raises the opposite ratio upon replacement. Reversibility gives the hard ratio at gap $d+4$ after both replacements. Consequently, with the first wall plus by reversal,
\[
 H_W^b(d+4)\le
 \begin{cases}\log R_d & (b=+),\\ -\log R_d & (b=-)\end{cases}
 \le H_W^b(d).
\]

The bounds on the residuals transfer to bounds on their increments once we establish convexity. Under the path measure tilted by both endpoint weights, each of
$(P\ell_A/\ell_A)(X_0)$ and $(P\ell_B/\ell_B)(X_d)$ has mean $R_{d+1}/R_d$, while their product has mean $R_{d+2}/R_d$. The tilted path is a ferromagnet because the physical terminal couplings are nonnegative and $d\ge1$. The two functions have the same monotonicity for like walls and opposite monotonicities for unlike walls, so FKG gives convexity of the signed logarithm in both cases. We can now apply the secant bounds at finite width, let $W\to\infty$ at fixed secant endpoints and finally take $d$ large. The shift by four disappears at the amplitude scale. Sending $h$ to infinity at fixed size includes hard faces.
\end{proof}
\subsection{Nonuniform walls and simultaneous limits}
The comparison also measures the sensitivity of the residual to the microscopic surface. Once the individual surface terms are removed, the difference per area between the signed residuals is at most $h_b(d)-h_b(d+4)=O(d^{-3})$ in the width limit or limsup. This estimate concerns the residuals themselves and gives no $O(1/d)$ rate for the convergence of the force amplitude.

\begin{prop}[Uniformity in the surface pattern]\label{pattern}
Keep one sign on each face. Allow arbitrary ferromagnetic terminal couplings $J_{ij}$ and magnitudes $h_i$. On each face set
\[
 D_i=\sum_{j\sim i\ \mathrm{in\ face}}|J_{ij}-K|,\qquad
 S_i=\sum_{j\sim i\ \mathrm{in\ face}}J_{ij}.
\]
It suffices at every site that
\[
 h_i\ge D_i+b_K\big(\max\{5K,K+D_i+S_i\}\big).
\]
For $W/d\to\infty$ the scaled forces with subtraction $W^{-2}\log\lambda$ have the hard-wall limits of Theorem~\ref{main} uniformly over these patterns. The same holds for the iterated limit with $p_\infty$, using upper and lower width limits if necessary. Compare $d$ and $d+1$ using exactly the same terminal data.
\end{prop}
\begin{proof}
Replace $JH$ by the sum of the terminal bond energies and $h\sum u_i$ by $\sum h_i u_i$. The two half-log increments to dominate at site $i$ are at most $b_K(5K)$ and $b_K(h_i+S_i)$. The available increment is at least $h_i-D_i$. If $h_i\ge K+D_i$ it suffices directly, and otherwise the displayed hypothesis applies. Hence the same sandwich and signed convexity hold for every pattern. To apply the secant argument we hold the pattern fixed across the auxiliary separations as well. At each fixed relative secant length Lemma~\ref{cut} gives scaled error $O(d/W)$ for the hard residuals. The fixed shift disappears in the scaling limit. This proves the simultaneous statement, and the same secants at fixed $d$ give the iterated statement by taking width limits first.
\end{proof}
This does not cover zero-field free faces or sign changes within a face. The simultaneous argument also works for periodic normal boundaries via the diagonal statistic in Section~\ref{inputs}. 
\subsection{The choice of pressure at finite width}
For transversely periodic cylinders one can replace $p_W=W^{-2}\log\lambda$ by $p_\infty$ in the simultaneous limit. Following the transfer-trace doubling method used in the massive setting in \cite[\S4.4]{Mass}, we estimate the error at criticality. The area estimates of Section~\ref{inputs} still hold. Open the two transverse seams after dropping the observed rims, then use the same local bands, lifting neighbourhoods of diameter less than half the period when necessary. Next we show
\[
 0\le p_W^{\rm tor}-p_\infty\le C W^{-3}.
\]
In a fully periodic box with shortest side $r$ and remaining area $B$, take the transfer along that side. Doubling it lowers the pressure per site by
\[
 \frac{\log\tr P^r-\tfrac12\log\tr P^{2r}}{rB}
 \in \left[0,\frac{\log\tr P^r}{rB}\right]
\]
by positivity of the spectrum. In the corresponding infinite cylinder, reveal one layer against a prescribed layer at distance $r$ in $O(B/r^2)$ patches of diameter at most $r/10$. Each conditional probability ratio is bounded by local comparison in a lifted box, using the same previous pins. Hence every $\log r_{ij}$ is at most $CB/r^2$. The diagonal sum $\tr P^r=\sum_i p_i r_{ii}$ has the same log bound. Starting with periods $W,W,2^j W$, successively double the two short periods until reaching the cube of side $2^j W$. The total loss is $O(W^{-3})$ by geometric summation. Let $j\to\infty$.

For free sides, adding the two transverse seams costs between $2W\log\cosh K$ and $2WK$ in log partition per unit length. For each bond the ratio is $\cosh K(1+\tanh K\,\E\sigma_i\sigma_j)$, with nonnegative correlation in the zero-field cylinder before insertion. Thus
\[
 p_\infty-p_W^{\rm free}\asymp W^{-1}.
\]
Consequently in a free-sided simultaneous film limit with $W/d\to\infty$, using $p_\infty$ gives the same scaled amplitude precisely when $d^3/W\to0$. For instance $W=d^2$ would give a divergent negative offset. This issue is absent in the iterated limit.

\section{Physical interpretation and verification}\label{companion}
\subsection{What the simulations measure}
To relate the theorem to a force measurement, consider equal numbers of films with like and opposite walls, all of the same thickness. Keeping the walls fixed during each measurement and averaging the results gives
\[
 \tfrac12\big(\Fac_{+-}+\Fac_{++}\big)(d+\tfrac12)
   =\tfrac12(\mathcal R_d-\mathcal A_d)
   \ge \tfrac{\delta}{2}\mathcal A_d>0 .
\]
The mean thus remains repulsive even in the thinnest film. At large thickness its scaled limit is $a_--a_+>a_-/4$, whereas reversing one wall measures the sum $a_-+a_+$ through the residual free energy. These two experiments probe different combinations of amplitudes.

Table~\ref{tab:mc} puts the strict lower bound on the ratio in perspective. A comparison with the published numbers requires care with the conventions for thickness and the factor of two between free energy and force.

Write $\Delta_b$ for the coefficient of $d^{-2}$ in the reduced residual free energy per area and $\theta_b(0)$ for the coefficient of $d^{-3}$ in the signed force. In our convention
\[
 (\Delta_{++},\Delta_{+-},\Delta_{\per})=(-a_+,a_-,-a_p),\qquad
 \theta_b(0)=2\Delta_b .
\]
Hasenbusch counts $L_0$ interior layers, so $d=L_0+1$ for fixed walls \cite[\S II.A]{Has}. A bounded shift leaves the leading coefficients unchanged.

\begin{table}[ht]
\centering\small
\caption{Published Monte Carlo estimates at bulk criticality. Parentheses give the authors' uncertainties. The first two rows estimate the individual forces. The next two measure the cost of reversing a wall.}\label{tab:mc}
\smallskip
\begin{tabular}{@{}llrl@{}}
\toprule
Model & Quantity & Estimate & Source\\
\midrule
Ising & $\theta_{++}(0),\ \theta_{+-}(0)$ & $-0.75(6),\ 5.42(4)$ & \cite[p.~13]{VG2}\\
Improved Blume--Capel & $\theta_{++}(0),\ \theta_{+-}(0)$ & $-0.820(15),\ 5.613(20)$ & \cite[(50)--(51)]{Has}\\
Ising & $\Delta_{+-}-\Delta_{++}$ & $3.200(5)$ & \cite[(37)]{Has12}\\
Improved Blume--Capel & $\Delta_{+-}-\Delta_{++}$ & $3.208(5)$ & \cite[(40)]{Has12}\\
Ising & $\Delta_{\per}$ & $-0.1531(4)$ & \cite[Table II]{Per}\\
\bottomrule
\end{tabular}
\end{table}

For the Ising model the first row gives $5.42-0.75=4.67$ for the scaled excess repulsion and a magnitude ratio of about $7.23$. The second row gives $4.793$ and $6.85$ for the improved Blume--Capel model. These central values illustrate the scale of the effect and the distance between the rigorous lower bound and the numerical estimates. Differences in the treatment of finite thickness complicate comparisons between fits \cite[\S IV.A]{Has12}. In particular, Hasenbusch's Ising estimate $3.200(5)$ in the third row is an estimate of $a_-+a_+$. It corresponds to $6.400(10)$ for the scaled \emph{sum} of the magnitudes, whereas the leading excess is $2(a_--a_+)$.

A second way to measure the mean force is to split one wall into equal plus and minus halves opposite a homogeneous plus wall. Parisen Toldin and Dietrich \cite[(71)]{PT} identified the film force in this geometry with the average of the two homogeneous forces. In the iterated limit this follows directly by cutting the bonds between the halves. At fixed $d$ the cut changes only $O(Wd)$ bonds, at cost $O(KWd)$ in log partition. Division by $W^2$ and passage to the width limit remove that cost both at $d$ and at $d+1$. The argument also applies to the spin-one model at fixed coupling. The macroscopic step lies outside the uniform-sign hypothesis of Section~\ref{wall}.

For the improved Blume--Capel model at crystal field $0.655$, the step geometry therefore probes $D=(\theta_{+-}(0)+\theta_{++}(0))/2$. Parisen Toldin, Tr\"ondle and Dietrich \cite[(13), Table~1]{Step} report extrapolations $2.398(5),2.406(11),2.41(2)$ for minimum thicknesses $8,12,16$. Combining them with $S=\Delta_{+-}-\Delta_{++}=3.208(5)$ from \cite[(40)]{Has12} gives $(S+D)/(S-D)\simeq 6.92,7.00,7.04$, respectively. These ratios use the published central values. Their variation with the fit range illustrates why they give no error bound for the Ising ratio.

The theorem establishes convergence but supplies neither the numerical amplitudes nor a rate in $d$. In particular, it does not select a correction term for a finite-size fit. When the wall pattern varies across samples, Proposition~\ref{pattern} requires the same pattern in the two films entering a single force difference. Even for a fixed pattern the pressure subtraction matters, as the example $W=d^2$ in Section~\ref{wall} illustrates.

\subsection{Lean companion and scope of verification}
The companion \cite{Comp} separates three implications of the hypotheses in Theorem~\ref{main}. The guide in \texttt{Lean/README.md} lists the assumptions and the proof files for each step.
\begin{itemize}
\item \texttt{CubicOrder.film\_orders} gives all four $d^{-3}$ comparisons and the uniform strict factor at every thickness from the residual bounds, curvature, periodic monotonicity and the summed midpoint inequality. It requires no limit of scaled residuals.
\item \texttt{Limit.film\_amplitudes} derives the limiting forces and the limiting difference using also the comparison between meshes \eqref{key}. The formal argument proves convergence without assuming the amplitudes exist.
\item \texttt{StrictFilm.limiting\_ratio} proves convergence of the force ratio to a value strictly above $4/3$ from the wall inputs and the uniform slab bound of Appendix~\ref{strictfour}. The companion separately checks the six-edge differentiation, reflected cumulant identity, exponential estimate from moment signs, packing arithmetic and removal of the slab. The bound $a_-/a_+\ge4/3$ uses only the summed midpoint comparison and the positive residual limits.
\end{itemize}
Other modules check the trace and second-moment identities, the area estimate given a cut bound, and parts of the observation argument. These include the finite lattice condition under marginalization, estimates for rare assignments, the patch sum and a total variation criterion for Gaussian observations.

The written proof supplies the Ising measures and their spatial estimates, the geometric cuts, the identification of the folded and conditional laws, and the derivation of \eqref{key} for the lattice. It also supplies the continuum input, the uniform choice of smeared tests and the passage from fields to pins in Appendix~\ref{strictfour}. The formalization does not import \cite{Source} or prove Theorem~\ref{main} from the Ising Hamiltonian.

\paragraph{Authorship and use of AI.}
K. H\"ubner directed the project. OpenAI Codex was used extensively to develop arguments, search for prior work, draft and revise the text, implement Lean proofs and run internal checks. This manuscript is primarily AI-generated. Internal checks do not constitute independent peer review.

\clearpage
\appendix
\section{Why the limiting ratio exceeds four thirds}\label{strictfour}
In Section~\ref{folding} the probability of fixing the middle layer between opposite walls was compared with the probability of fixing it in an unconditioned cylinder. The extra cost per area, in the width limit, is $H(n)-h_-(2n)$, where $H=h_--h_+$. Equality in the amplitude bound would force this cost to be $o(n^{-2})$. We show that one group of four spin averages already carries a positive cost on scale $n$, and that sufficiently separated groups retain a fixed fraction of this cost when imposed together.

\begin{prop}\label{strictprop}
Assume the spatial estimates of Section~\ref{inputs}, the bulk inputs of Section~\ref{alternative} and the four-point properties stated below. For some $c_*>0$ and all sufficiently large $n$,
\[
 n^2[H(n)-h_-(2n)]\ge c_* .
\]
Consequently, when $n^2h_\pm(n)\to a_\pm$ with $a_+>0$, one has $3a_-/4-a_+\ge c_*$ and $a_-/a_+>4/3$.
\end{prop}

\paragraph{Four-point input.}
For four centred variables write
\[
 J(X_1,X_2,X_3,X_4)=
 \tfrac12\left(\sum_{\{ij,kl\}}\E[X_iX_j]\E[X_kX_l]
                         -\E[X_1X_2X_3X_4]\right),
\]
where the sum runs over the three pairings. We use the same letter for the corresponding continuum density at distinct points. This is minus one half of the fourth joint cumulant. At separated points $J$ is smooth, Euclidean invariant and homogeneous of degree $-4\Delta$ with $\Delta>0$ \cite[Theorem~2.1(1),(3), (2.4), (3.3)]{II}. We need no numerical estimate of $\Delta$.

At a regular tetrahedron $J$ is strictly positive. To see why positivity survives localization, use the lattice lower bound of \cite[Theorem~2.12]{I} by a positive constant times the smallest of the three pair products. Average with four smooth nonnegative tests of integral one in small disjoint balls about the vertices, using the sums $L_n$ of Section~\ref{alternative}. All lattice separations are comparable to $n$, so the lower bound is a constant times $b_n^4g(n)^2\asymp1$ for sufficiently large $n$ at each fixed choice of balls. The constant stays positive as the balls shrink. Taking $n\to\infty$ first and then shrinking the balls gives the assertion by continuity.

\begin{proof}
\emph{Step 1. Reflection compares two cumulants.}
Let $\theta$ reflect in $x_1=0$. In a symmetric free box choose spin sums $U_1,U_2$ with nonnegative reflection-invariant coefficients, and spin sums $V_1,V_2$ with nonnegative coefficients supported in $x_1>0$. Write $D_i=V_i-\theta V_i$, $U=U_1+U_2$ and $D=D_1+D_2$. The folding argument of Section~\ref{folding}, now with no end pins, gives the mixed-moment sign
\[
 \Cov(U_1^{i_1}U_2^{i_2},D_1^{j_1}D_2^{j_2})\le0
 \qquad(i_1,i_2,j_1,j_2\in\{0,1,\ldots\}).
\]
Indeed, the $U_i$ depend only on agreement spins, including the plane, while the $D_i$ depend only on disagreement spins. Given the agreement set the two systems are independent. If the total degree on either side is odd, spin reversal on that side gives zero. Otherwise the expansion has nonnegative coefficients and Griffiths' inequalities make the first conditional moment increasing in the agreement set and the second decreasing. FKG gives the sign, as in the mixed-moment argument of Lebowitz \cite[(2.5)]{Leb}. This comparison passes to the free bulk state.

Since $\E[U_iD_j]=0$ by reflection, the two cross pairings vanish. Expanding $D_1,D_2$ and reflecting both variables in two of the terms gives
\begin{align*}
 \Cov(U_1U_2,D_1D_2)&=-4\,\mathcal J,\\
 \mathcal J&=J(U_1,U_2,V_1,V_2)-J(U_1,U_2,V_1,\theta V_2).
\end{align*}
In particular $\mathcal J\ge0$. For the continuum comparison use the grid samples $L_n(f)=b_nn^{-3}\sum_z f(z/n)\sigma_z$ throughout. Sampling at sites preserves reflection exactly when the first two tests are even in $x_1$. Take the bulk scaling limit for four smooth bumps of integral one, then shrink them to distinct points $a,b$ on the plane and $y,z$ on its positive side. This yields
\[
 J(a,b,y,z)\ \ge\ J(a,b,y,\theta z).
\]

\emph{Step 2. A shape for which the comparison is strict.}
We want to change a distance on the left while keeping the entire reflected configuration on the right fixed up to isometry. For $s$ near one take
\[
 a,b=(0,\pm\tfrac12,0),\qquad y,z=(h,0,\pm s/2),\qquad
 h=\tfrac12\sqrt{3-s^2}.
\]
Five distances are one on both sides. The sixth is $s$ on the left and $\sqrt3$ on the right, since $4h^2+s^2=3$ (Figure~\ref{fig:fold}). The reflected points are coplanar but distinct, so their value $B$ is well defined and independent of $s$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[ink!60] (-3.35,0)--(3.35,0) node[right] {$x_1=0$};
\coordinate (y) at (-1.1,1.556);
\coordinate (z) at (1.1,1.556);
\coordinate (r) at (1.1,-1.556);
\draw[sea,very thick] (y)--node[above,text=sea] {$s$} (z);
\draw[ink!60,densely dashed,->] (1.1,1.42)--(1.1,-1.42);
\draw[rust,very thick] (y)--(r);

\node[rust,fill=white,inner sep=1pt] at (.54,-.764) {$\sqrt3$};
\fill[ink] (0,0) circle (2pt) node[above right] {$a,b$};
\fill[sea] (y) circle (2pt) node[left] {$y$};
\fill[sea] (z) circle (2pt) node[right] {$z$};
\fill[rust] (r) circle (2pt) node[right] {$\theta z$};
\end{tikzpicture}
\caption{View along the edge $ab$, so the two vertices project to the same point. As $s$ varies, the segment $yz$ changes length while $y$ and $\theta z$ remain opposite ends of a diameter of length $\sqrt3$. All distances from $a$ or $b$ to either moving point remain one.}\label{fig:fold}
\end{figure}

Near the regular tetrahedron write the unreflected value as a smooth function $F$ of the six edge lengths. Indeed the squared distances determine the Gram matrix of the three edge vectors from one vertex. This matrix is positive definite near the regular shape, and its Cholesky factor gives a smooth realization. The reflected comparison reads $F(\mathbf1+t e_i)\ge B$ for small $|t|$, where $e_i$ changes one edge. Relabelling the vertices gives the same inequality for each edge.

If $F(\mathbf1)=B$, all six first derivatives would vanish. Yet homogeneity gives
\[
 \sum_{i=1}^6\partial_iF(\mathbf1)
    =\left.\frac{d}{dr}F(r\mathbf1)\right|_{r=1}
    =-4\Delta F(\mathbf1)<0 .
\]
In fact the derivatives are equal by symmetry and each is $-2\Delta F(\mathbf1)/3$. This proves $F(\mathbf1)>B$. Rychkov, Simmons-Duffin and Zan \cite[Fig.~1 and footnote~2]{RSZ} and Chang et al.\ \cite[(1.2)]{II} use tetrahedra to study a four-point function divided by its Wick sum. Such a quotient is invariant under dilation. Here the nonzero derivative of the unnormalized cumulant is essential.

\emph{Step 3. Keeping the cost uniform as the central slab narrows.}
The strict comparison concerns distinct continuum points. We need spin sums with bounded variance whose central supports eventually occupy a small fraction of the film thickness. Dilate the regular configuration so that $y,z$ have height two and choose fixed tests of integral one in small disjoint balls about them, entirely above height one. For the central tests take
\[
 f_i(x_2,x_3)\rho_q(x_1),\qquad \rho_q(t)=q\rho(qt).
\]
All factors are smooth, nonnegative and of integral one. The tangential supports around the dilated $a,b$ are small, disjoint and fixed, and $\rho$ is even with support in $(-1,1)$. By continuity, the difference of the two continuum kernels is bounded below by a positive constant throughout the product of these supports once $q$ is sufficiently large. Integrating and using convergence of the sampled moments at each fixed $q$ gives
\[
 \mathcal J\ge c>0 \qquad(q\ge q_0,\ n\ge N(q)\ge q).
\]
Only the threshold for $n$ may deteriorate with $q$.

To check the variances, hold each sampled value constant on its lattice cell. For the central tests the integral in the normal coordinate is bounded uniformly in the transverse point, since $n^{-1}\sum_j\rho_q(j/n)\to1$ at each fixed $q$. Increasing $N(q)$ makes this sum at most two. The covariance kernel from Section~\ref{alternative} is bounded almost everywhere by
\[
 C|x-y|^{-p}\le C|x_\perp-y_\perp|^{-p}.
\]
The right side is locally integrable in the two transverse coordinates because $p<2$. The fixed tangential supports thus give a variance bound independent of $q$, and the outer tests satisfy the same bound. This order of limits avoids requiring a continuum field on a plane.

\emph{Step 4. Converting the cumulant gap into a pinning cost.}
For $L=\ell\cdot\sigma$ with $\ell\ge0$, equation~\eqref{ky} at $a=b=t\ell/2$ bounds the second derivative of $\log\E e^{tL}$ by $\Var_0 L$ for $t\ge0$. Integration at zero and spin reversal yield $\E e^{tL}\le e^{t^2\Var_0 L/2}$ for real $t$. Apply this to $U$ and use Cauchy--Schwarz on the two sums with nonnegative coefficients whose difference is $D$. We obtain a uniform bound $\E e^U\,\E e^D\le M$.

In the expansion of $\Cov(U^2,D^2)$ every term has the same weak sign. Keeping only the product of the two cross terms and then retaining only degree $(2,2)$ in the exponential expansion gives
\[
 \Cov(U^2,D^2)\le4\Cov(U_1U_2,D_1D_2)\le-16c,\qquad
 \Cov(e^U,e^D)\le\tfrac14\Cov(U^2,D^2)\le-4c .
\]
At each fixed mesh the sums are bounded, so the series converge absolutely. Since $-\log x\ge1-x$, we may retain a cost $\eta=2c/M>0$ in the inequality
\[
 -\log\frac{\E e^{U+D}}{\E e^U\,\E e^D}\ge\eta .
\]

This cost cannot decrease when we increase any symmetric or antisymmetric field strength. With these fields the two folded systems have nonnegative fields on their respective sets. A symmetric off-plane pair contributes twice its field on agreement sites only. The conditional mean of a symmetric spin sum increases with the agreement set and that of a reflected difference decreases. Thus their covariance, the mixed derivative of log partition, is nonpositive as in \cite[\S4, (6a), (7a)--(7b)]{vB}. Integrating from zero in the other field proves the monotonicity.

Let $E$ pin the sites of positive central weight plus, and $B'$ pin sites of positive outer weight plus and their reflections minus. Applying the monotonicity in a finite symmetric box, taking the pinning limit and then exhausting the lattice gives
\[
 -\log\frac{\Prob(E\cap B')}{\Prob(E)\Prob(B')}\ge\eta .
\]
The same argument permits adding reflected sets of pins.

\emph{Step 5. From a group of patches to the film.}
Pack $k\ge\kappa(W/n)^2$ transverse translates into a stationary cylinder with free sides and disjoint buffers as in Section~\ref{packing}. The group diameters are $O(n)$ independently of $q$. For each of $E,B',E\cap B'$, the log probability given all earlier events of its type differs from its single-group bulk value by at most $\eta/6$. Indeed take enough shells that the conditional probability divided by its bulk value has oscillation at most $\tanh(\eta/12)$. Its bulk mean is one, so the ratio of maximum to minimum is at most $e^{\eta/6}$. The conditional specifications inside the shell agree. Each group therefore retains a cost of at least $\eta-3(\eta/6)=\eta/2$.

Put $m=\lfloor n/q\rfloor$. Pin the whole slab $|j|\le m$ plus and add opposite walls at $\pm n$, keeping the existing pins beyond them. Once those two walls are fixed, the exterior pins cancel from the normalized probability by the Markov property. Given the slab, the two sides are independent and start at its plus faces. The probability of the slab itself cancels as well. In terms of the two-layer densities of Section~\ref{inputs}, the enlarged ratio is therefore
\[
 \frac{r_{+,+}(n-m)\,r_{+,-}(n-m)}{r_{+,-}(2n)} .
\]
Its cost is at least $k\eta/2$, so the width limit gives $n^2[H(n-m)-h_-(2n)]\ge\kappa\eta/2$.

It remains to remove the extra central layers. Section~\ref{strict} gives $0\le H(j)-H(j+1)\le Cj^{-3}$, independently of the amplitude limits. For $q\ge2$,
\[
 0\le n^2[H(n-m)-H(n)]\le Cn^2m/(n-m)^3\le8C/q .
\]
Choose $q$ once so that $8C/q\le\kappa\eta/4$, and only then take $n$ sufficiently large. This proves the residual bound with $c_*=\kappa\eta/4$. When the amplitudes exist, $n^2h_-(2n)\to a_-/4$, which proves the strict inequality.
\end{proof}
The proof gives no explicit numerical margin above $4/3$.

\end{document}